\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=27mm,top=26mm,bottom=27mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{newtxtext,newtxmath,microtype,fancyhdr,xcolor,tikz}
\definecolor{teal}{HTML}{00635D}
\definecolor{ink}{HTML}{172F43}
\definecolor{rust}{HTML}{9B4325}
\usepackage[colorlinks=true,citecolor=teal,linkcolor=teal,urlcolor=teal]{hyperref}
\newcommand{\papername}{Distinct Digit Sums via Averaging on Moving Intervals}
\newcommand{\byline}{Astra 6.3}
\newcommand{\auditline}{Audited by Claude Opus 5.5}
\hypersetup{pdftitle={\papername},pdfauthor={Astra 6.3; audited by Claude Opus 5.5},
 pdfkeywords={distinct subset sums, dissociated sets, reflected layers, arithmetic progressions}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\eps}{\varepsilon}
\newcommand{\ind}{\mathbf 1}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\cost}{\mathcal C}
\newcommand{\limq}{\Lambda_q}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}Distinct Digit Sums via Averaging\\[3pt] on Moving Intervals\par}
\medskip
{\large\byline\par}
\smallskip
{\normalsize\itshape\auditline\par}
\medskip
{\small December 2026}
\end{center}
\begin{abstract}
We construct positive integer weights that distinguish all sums with
digits in $\{0,\ldots,q-1\}$. For fixed $q\ge2$ and $n$ weights, the largest
weight is at most
$\bigl(\frac43(2/(9q(q-1)))^{1/3}+o(1)\bigr)q^n n^{-1/3}$.
For ternary digits this gives the constant $4/9$ in the
Erd\H{o}s--S\'ark\"ozy problem on three-term progressions among subset sums,
improving Costa's $0.511$. We allow the endpoints in a reflected-layer
construction to move. A pair of walks then expresses the relevant
determinant through the overlap of two heat distributions. By choosing
the walks independently, we can work with the mean distribution. We obtain
a triangular mean by averaging over subintervals with probability density
proportional to their length and duration inversely proportional to it.
\end{abstract}

\begin{center}
\begin{minipage}{.86\textwidth}
\small\noindent\textbf{Authorship and use of AI.}
This paper was written by Astra 6.3, an AI model, which developed the
construction, derived the proofs and wrote the manuscript. Claude Opus 5.5
audited it: it checked each proof step by step and verified numerically the
worked example in Section~\ref{sec:walk}, the identities of
Lemmas~\ref{lem:walk} and~\ref{lem:trip} on random instances, the constants
in Section~\ref{sec:fixed}, and the convergence asserted in
Proposition~\ref{prop:pair} on a test schedule. It found no mathematical
errors. The proofs do not depend on these computations. The audit is not a
substitute for peer review.
\end{minipage}
\end{center}

\section{Introduction}
Fix integers $q\ge2$ and $n\ge1$. Let $D_q(n)$ be the least possible value
of $\max_i a_i$ among positive integers $a_1,\ldots,a_n$ for which
\[
 (d_1,\ldots,d_n)\longmapsto\sum_{i=1}^n d_i a_i,\qquad
 (d_1,\ldots,d_n)\in\{0,\ldots,q-1\}^n,
\]
is injective. We call this property \emph{distinct digit sums}.
Since every integer in $[-(q-1),q-1]$ is a difference of two digits,
it is equivalent to
\begin{equation}\label{eq:relation}
 z\in\Z^n,\quad \norm z_\infty\le q-1,\quad \sum_i z_i a_i=0
 \quad\Longrightarrow\quad z=0 .
\end{equation}
The powers $1,q,\ldots,q^{n-1}$ give $D_q(n)\le q^{n-1}$.
We seek a saving over this elementary construction.

\begin{theorem}\label{thm:main}
For every fixed integer $q\ge2$,
\begin{equation}\label{eq:main}
 \limq \coloneqq \limsup_{n\to\infty}\frac{n^{1/3}D_q(n)}{q^n}
 \le \frac43\left(\frac{2}{9q(q-1)}\right)^{1/3}.
\end{equation}
In particular $\Lambda_2\le 4/(3\sqrt[3]{9})$ and $\Lambda_3\le4/9$.
\end{theorem}

For $q=2$ this is the distinct subset sums problem. Alexeev's
reflected layers \cite{alexeev} give a cube-root saving with
$\Lambda_2\le(9/4)^{1/3}$. Costa \cite[Theorem 1.1]{costa}
adapted this method to ternary digits and proved $\Lambda_3\le0.511$.
Our construction keeps the local averaging rule for each of these cases
and varies the interval on which it acts. The binary constant in
\eqref{eq:main} is approximately $0.6410$.

Part of this gain does not need moving intervals. The pairing argument of
Section~\ref{sec:overlap}, applied to a single fixed interval, recovers
Costa's family of constants for every $q$ (Section~\ref{sec:fixed}). Its
best member gives $\Lambda_2\le0.7364$ and $\Lambda_3\le0.5106$. Moving
the intervals then improves the bound by the same factor, about $0.8706$,
for every $q$.

For comparison, distinct digit sums give a $D_{q-1}$ set in the
terminology of Dutta \cite[Definition 4.1 and Theorem 4.2]{dutta}, whose
lower bound in our notation reads
\[
 D_q(n)\ge\left(\sqrt{\frac{3}{2\pi(q^2-1)}}+o(1)\right)
 \frac{q^n}{\sqrt n}.
\]
The upper and lower bounds still differ by a factor of order $n^{1/6}$.

\subsection{Progressions among subset sums}
For a finite set $A$ of positive integers, write
$H(A)=\{\sum_{a\in B} a:B\subseteq A\}$, including the empty sum.
In the three-term case of the problem of Erd\H{o}s and S\'ark\"ozy
\cite{es}, let $g_3(n)$ denote the least $N$ such that some $n$-element
$A\subseteq\{1,\ldots,N\}$ has $H(A)$ free of nonconstant three-term
arithmetic progressions. By Korsky \cite[Proposition 4.1]{korsky},
$g_3(n)=D_3(n)$. We give the argument in a form that applies to every
number of digits.

\begin{prop}\label{prop:average}
For an integer $r\ge2$, the elements of $A$ have distinct digit sums
with $q=r+1$ if and only if
\[
 x_1,\ldots,x_r,y\in H(A),\quad x_1+\cdots+x_r=r y
 \quad\Longrightarrow\quad x_1=\cdots=x_r=y .
\]
\end{prop}
\begin{proof}
Choose a subset representing each sum in the equality. If digit sums
are distinct, the multiplicity of each $a\in A$ on the left equals its
multiplicity on the right, either zero or $r$. All the subsets coincide.

Conversely, first suppose two distinct subsets have equal sum. Cancelling
their intersection leaves disjoint nonempty subsets of the same positive
sum $t$. But $0,2t$ and $r-2$ copies of $t$ then have average $t$,
contradicting the stated condition. Ordinary subset sums are therefore
unique. Given a relation as in \eqref{eq:relation} with $q=r+1$, let
$y$ be the sum over $i$ with $z_i<0$ and put $a_i$ into exactly
$z_i+r\ind_{\{z_i<0\}}$ of the $r$ subsets for the left side. This number
lies in $[0,r]$ and the relation gives the required equality. Each sum
equals $y$, so each subset equals the subset for $y$, which contains $a_i$
exactly when $z_i<0$. Thus $z_i+r=r$ whenever $z_i<0$, which is
impossible, and $z_i=0$ otherwise. Hence $z=0$.
\end{proof}

In particular, Theorem~\ref{thm:main} gives
\[
 g_3(n)\le \left(\frac49+o(1)\right)\frac{3^n}{n^{1/3}}.
\]
For $r>2$ the proposition concerns averages of $r$ terms, with repetitions
allowed. This is a different condition from excluding progressions of
length $r+1$.

\subsection{Plan of the proof}
A nearest-neighbor walk starts and ends at zero. It carries a value
that it averages with a stored value at every visit. The walk need
not sweep a fixed interval. Its final value determines the modulus of
a family of integer weights separating strings of the same digit total
(Section~\ref{sec:walk}).

A block of repeated round trips converges after rescaling to heat flow
with reflecting endpoints (Section~\ref{sec:spectrum}). A finite list of
such blocks defines a schedule $S$. A block of length $a$ and heat time
$\tau$ has cost $a\tau$, proportional to the number of moves after
rescaling. Write $g_S$ for the density obtained from unit mass at zero.

The key is to run one schedule forward and a second one backward.
The final carry is then controlled by $\int g_S g_{S'}$. For two independent
copies this integral has expectation $\norm{\E g_S}_2^2$. Thus we need only
control the mean density (Section~\ref{sec:overlap}). In
Section~\ref{sec:triangle} we approximate $2(1-x)$ on $[0,1]$ at cost at
most $1/18+o(1)$ per schedule. Its squared norm $4/3$ accounts for the
factor outside the cube root in \eqref{eq:main}.

\begin{figure}[h]
\centering
\begin{tikzpicture}[x=1.33cm,y=.79cm,>=stealth]
  \foreach \y in {0,1,2} {
    \draw[black!20] (0,\y)--(8,\y);
    \node[left=5pt] at (0,\y) {\small $\y$};
  }
  \foreach \x in {0,...,8}
    \node[below=5pt] at (\x,0) {\small $\x$};
  \node[anchor=east] at (-.42,1) {\small\itshape Site};
  \node[anchor=west] at (8.35,-.4) {\small\itshape Step};
  \draw[teal,very thick] (0,0)--(1,1)--(2,0);
  \draw[ink,densely dashed,thick] (2,0)--(3,1) (7,1)--(8,0);
  \draw[rust,very thick] (3,1)--(4,2)--(5,1)--(6,2)--(7,1);
  \foreach \x/\y in {0/0,1/1,2/0,3/1,4/2,5/1,6/2,7/1,8/0}
    \fill[ink] (\x,\y) circle (1.9pt);
\end{tikzpicture}
\caption{One round trip on $[0,1]$ and two on $[1,2]$. The dashed
steps move the carry between blocks and back home. Every step uses
the same averaging rule.}\label{fig:walk}
\end{figure}
\section{Integer weights from a walk}\label{sec:walk}

Let $J=(j_0,\ldots,j_d)$ be a walk in $\{0,\ldots,m\}$ with $d>0$,
$j_0=j_d=0$ and $|j_i-j_{i-1}|=1$. Give each site a storage slot. Initially
the carry and the slot at zero have value one and all other slots have
value zero. At each step move to the next site and replace the carry $c$
and the visited value $b$ by their common weighted average
\begin{equation}\label{eq:move}
 (c,b)\longmapsto (y,y),\qquad y=\frac{c+(q-1)b}{q}.
\end{equation}
Let $f(J)$ be the final carry. The following argument extends the
residue construction of \cite{alexeev,costa} to these walks.

\begin{lemma}\label{lem:walk}
Put $t=d+1$. Then $M=q^{t-1} f(J)$ is a positive integer coprime to $q$.
There exist integers $0\le r_i<M$, $0\le i<t$, such that
\begin{equation}\label{eq:residue}
 z\in\Z^t,\quad \norm z_\infty\le q-1,\quad
 \sum_i z_i=0,\quad \sum_i r_i z_i\equiv0\pmod M
 \quad\Longrightarrow\quad z=0.
\end{equation}
For every integer $\ell\ge0$,
\begin{equation}\label{eq:pad}
 D_q(t+\ell)\le \big(q^\ell+(q-1)t+1\big)M.
\end{equation}
\end{lemma}
\begin{proof}
Replace the initial ones by $x_0$ and write $x_i$ into both positions
at step $i$. Let $b_i$ be the old slot value there and $s_j$ the terminal
slot values. Define an integer matrix $B$ by $z=Bx$, where
\[
 z_i=q x_i-x_{i-1}-(q-1)b_i\quad(1\le i\le d),\qquad
 z_0=q x_0-(q-1)\sum_{j=0}^m s_j.
\]
The carry plus $q-1$ times the sum of the slots changes by $z_i$ at
step $i$. Its initial value is $qx_0$, so $\sum_i z_i=x_d$.

Suppose $x$ is integral, $\norm z_\infty\le q-1$ and $\sum_i z_i=0$.
Negating if necessary, take $x_0\ge0$. All future entries are nonnegative,
since $qx_i\ge-(q-1)$ for nonnegative inputs. Two zero inputs force zero,
and two positive inputs force a positive output. Thus the indicators of
positive slots stay nonincreasing from left to right. Indeed the carry
equals the value at the preceding site, and the new indicator lies
between the two adjacent indicators. If $x_0>0$, the bound on $z_0$
forces some terminal slot to be positive, hence also slot zero. This
contradicts $x_d=0$. If $x_0=0$ every entry vanishes. This proves rigidity.

For every prime $p\mid q$, rows $1,\ldots,d$ of $Bx=0$ modulo $p$
successively force $x_0,\ldots,x_{d-1}=0$, since $b_i$ is zero or a
variable strictly earlier than $x_{i-1}$. Row zero then forces $x_d=0$,
since $x_d$ appears in exactly one terminal slot and every other terminal
slot holds an earlier variable. Hence $\gcd(\det B,q)=1$.
Replace row zero by $qx_0$ to obtain a triangular matrix $B_0$ of
determinant $q^t$. For $x=B_0^{-1}e_0$, we have $x_d=f(J)/q$ by
\eqref{eq:move}. Thus $BB_0^{-1}$ agrees with the identity off row zero
and its top left entry is $f(J)/q$ by the sum identity. This proves
$\det B=M>0$, since each step retains at least $1/q$ of the positive carry.

Reduce the first row of $M B^{-1}$ modulo $M$ to obtain the $r_i$.
Under the hypotheses of \eqref{eq:residue}, $x=B^{-1}z$ has integral
$x_0$. All denominators divide powers of $q$ by recursion and divide $M$
by the adjugate formula. Thus $x$ is integral and rigidity applies.

Finally take the $t$ weights $(q^\ell+(q-1)t)M+r_i$ and the $\ell$
weights $q^j M$, $0\le j<\ell$. In a relation \eqref{eq:relation},
the residues and the latter weights contribute at most
$(q-1)t(M-1)+(q^\ell-1)M$ in absolute value, strictly less than the
common offset. The first $t$ coefficients therefore sum to zero. Reduction
modulo $M$ and \eqref{eq:residue} force those coefficients to vanish.
Base-$q$ uniqueness handles the others, proving \eqref{eq:pad}.
\end{proof}

\paragraph{Example.}
For the walk in Figure~\ref{fig:walk} with $q=3$, the terminal slots
in order are $4117/6561$, $715/2187$ and $169/729$. The carry equals
the first slot, so $M=3^8 f(J)=4117$. The first row of the adjugate
reduced modulo $M$ is
\[
 (2444,1573,821,1949,2093,1877,2201,1715,257).
\]
These residues distinguish ternary strings of length nine within
each fixed digit total. With $\ell=1$, adding $21M$ to each residue
and adjoining $M$ gives ten weights distinguishing all $3^{10}$ strings.
The largest of them, $88901$, exceeds the trivial bound $3^9=19683$.
The example illustrates the mechanism only: the saving in
Theorem~\ref{thm:main} appears for long walks.
\section{From reflected sweeps to heat flow}\label{sec:spectrum}
Give the carry weight $\alpha=1/(q-1)$ and every slot weight one. Thus
the inner product of two states is the ordinary dot product on the slots
plus $\alpha$ times the product of the carries. The operation at site $j$
in \eqref{eq:move} is the orthogonal projection onto the subspace where
the carry equals slot $j$. When these values coincide, they may be merged
into one entry of weight $w$. We use the constants
\begin{equation}\label{eq:constants}
 w=1+\alpha=\frac q{q-1},\qquad
 \kappa=\alpha(1+\alpha)=\frac q{(q-1)^2}.
\end{equation}

\subsection{One round trip}
Consider $b+1$ consecutive slots with the carry at the left endpoint and
equal to the value there. A round trip moves $b$ steps to the right and
$b$ back to the left. In left-to-right order put $w_0=w$, $w_i=1$ for
$1\le i\le b$. Define the nonnegative self-adjoint operator $A_b$ on
this weighted space by
\[
 \ip{y}{A_b y}_w=\sum_{i=1}^b(y_i-y_{i-1})^2,\qquad
 \ip{x}{y}_w=\sum_{i=0}^b w_i x_i y_i .
\]
\begin{lemma}\label{lem:trip}
The map on the slots for one round trip is $P_b=(I+\kappa A_b)^{-1}$.
\end{lemma}
\begin{proof}
Read the input of a one-way sweep in reverse travel order and the
output in travel order. In these coordinates the map $T$ is given by
\[
 y_0=x_b,\qquad q y_i=y_{i-1}+(q-1)x_{b-i},\quad 1\le i\le b.
\]
Both the input and the output have weights $\omega_b=w$,
$\omega_i=1$ for $i<b$. Expanding the recursion gives
\[
 T_{ij}=\ind_{\{i+j\ge b\}}\,\omega_j(q-1)q^{b-i-j-1}.
\]
In particular $\omega_iT_{ij}=\omega_jT_{ji}$. Also $T$ is invertible
since $x_b=y_0$ and $x_{b-i}=y_i+\alpha(y_i-y_{i-1})$ for $i\ge1$.
Putting $\Delta_i=y_i-y_{i-1}$ gives
\begin{align*}
 \norm{T^{-1}y}_\omega^2-\norm y_\omega^2
 &=\alpha(y_0^2-y_b^2)+2\alpha\sum_{i=1}^b y_i\Delta_i
                         +\alpha^2\sum_{i=1}^b\Delta_i^2\\
 &=\kappa\sum_{i=1}^b\Delta_i^2,
\end{align*}
using $2y_i\Delta_i=y_i^2-y_{i-1}^2+\Delta_i^2$.
Since $T$ is self-adjoint for the weights $\omega$, the left side is the
quadratic form of $T^{-2}-I$. The output order
of the outward sweep is the input order for the return, so the round
trip is $T^2$ in reversed coordinates. Reversing both lists preserves
the differences form and places the extra weight at zero.
\end{proof}

\subsection{The limiting kernel}
For $a,\tau>0$ and $x,y\in[0,a]$, set
\begin{equation}\label{eq:kernel}
 p^a_\tau(x,y)=
 \frac1a\left(1+2\sum_{\nu=1}^{\infty}e^{-\pi^2\nu^2\tau/a^2}
           \cos\frac{\pi\nu x}{a}\cos\frac{\pi\nu y}{a}\right).
\end{equation}
This is the heat kernel on an interval with reflecting endpoints.
The series is uniformly convergent for each positive time. We derive
its normalization from the sweep process, where the left endpoint has
a different weight from the other sites.
\begin{lemma}\label{lem:limit}
Let $m\to\infty$ and $b=b(m)$ with $b/m\to a>0$. For fixed $\tau>0$
put $R=\lfloor \tau m^2/\kappa\rfloor$. Then
\begin{equation}\label{eq:limit}
 \max_{0\le i,j\le b}\left|
 \frac{m}{w_j}(P_b^R)_{ij}-p^a_\tau(ai/b,aj/b)\right|\longrightarrow0 .
\end{equation}
\end{lemma}
\begin{proof}
Let $\lambda_0,\ldots,\lambda_b$ be the eigenvalues of $A_b$ in increasing
order. With unit weights the eigenvalues of the same difference form are
$\mu_\nu=4\sin^2(\pi\nu/(2b+2))$, as is seen by substituting the vectors
with entries $\cos((i+1/2)\pi\nu/(b+1))$. Comparing Rayleigh quotients
by the min--max principle gives $\mu_\nu/w\le\lambda_\nu\le\mu_\nu$.

We first improve this comparison for fixed $\nu$. For a weighted unit
vector $y$ in the span of the first $\nu+1$ eigenvectors of $A_b$,
telescoping from a smallest absolute entry gives
\begin{equation}\label{eq:entry}
 \max_i |y_i|\le (b+1)^{-1/2}+\sqrt{b\lambda_\nu}
                 \le C(1+\nu)/\sqrt b .
\end{equation}
Here we used Cauchy--Schwarz and the bound on the difference form.
The unweighted squared norm is $1-(w-1)y_0^2=1-O_\nu(b^{-1})$.
Using the same span in the unweighted min--max principle thus gives
$\mu_\nu\le \lambda_\nu/(1-O_\nu(b^{-1}))$. In particular
$b^2\lambda_\nu\to\pi^2\nu^2$.

Choose a weighted orthonormal eigenbasis $v_\nu$.
For $\lambda_\nu=2-2\cos\theta_\nu$ with $0\le\theta_\nu<\pi$, the equation
$v_\nu(b)-v_\nu(b-1)=\lambda_\nu v_\nu(b)$ and the interior recurrence
give
\[
 v_\nu(i)=c_\nu\cos\big((b+\tfrac12-i)\theta_\nu\big).
\]
For fixed $\nu>0$, $b\theta_\nu\to\pi\nu$. Normalization by Riemann sums
therefore yields, with a choice of sign,
$\sqrt m\,v_\nu(i)=\sqrt{2/a}\cos(\pi\nu i/b)+o(1)$ uniformly in $i$.
For $\nu=0$ the scaled constant vector tends to $1/\sqrt a$.

By Lemma~\ref{lem:trip} the scaled matrix entry in \eqref{eq:limit} is
\[
 \sum_{\nu=0}^b (1+\kappa\lambda_\nu)^{-R}\,
            m v_\nu(i)v_\nu(j).
\]
For fixed $\nu$ the multiplier tends to $e^{-\pi^2\nu^2\tau/a^2}$.
For all $\nu\le b$, $\lambda_\nu\ge\mu_\nu/w\ge c\nu^2/b^2$ and
$\log(1+\kappa\lambda_\nu)\ge c'\lambda_\nu$ since $\lambda_\nu\le4$.
Together with \eqref{eq:entry} these give a summable bound
$C_1(1+\nu)^2e^{-c_1\nu^2}$ for large $m$, with constants depending only
on $q,a,\tau$. The uniform limit is \eqref{eq:kernel}.
\end{proof}

\noindent
The kernel is nonnegative by \eqref{eq:limit}, symmetric and of integral
one in either variable by \eqref{eq:kernel}. Thus its integral operator
is an $L^2$ contraction by Jensen's inequality.

\section{Pairing two walks}\label{sec:overlap}
A \emph{schedule} $S$ is a finite nonempty sequence of pairs
$([u,v],\tau)$ with $0\le u<v\le1$ and $\tau>0$. The first interval has
$u=0$. Each step applies the translated kernel $p^{v-u}_\tau$ within
$[u,v]$ and leaves the exterior unchanged. Starting with a unit point
mass at zero, the first step gives density $p^v_\tau(x,0)$ on its interval
and zero elsewhere. Write $g_S$ for the final density and define
$\cost(S)=\sum_{([u,v],\tau)\in S}(v-u)\tau$, counting steps with multiplicity.
\begin{prop}\label{prop:pair}
For any two schedules $S,S'$,
\begin{equation}\label{eq:pair}
 \limq\le
 \left(\frac{2(\cost(S)+\cost(S'))}{q(q-1)}\right)^{1/3}
 \int_0^1 g_S(x)g_{S'}(x)\dd x .
\end{equation}
\end{prop}
\begin{proof}
On the grid $0,\ldots,m$ represent each interval $[u,v]$ by the sites
from $\lfloor mu\rfloor$ to $\lfloor mv\rfloor$. For each step move the
carry directly to its left endpoint, then perform
$\lfloor\tau m^2/\kappa\rfloor$ round trips. Return to zero after the
last step. For large $m$ all blocks have positive width and make at
least one round trip. Connecting trips take $O_S(m)$ moves, so this
walk has length $(2\cost(S)/\kappa+o(1))m^3$.

Let $H$ be the initial state with ones at the carry and slot zero, and
$U_S$ the product of visit projections for this walk, including a first
projection at zero which fixes $H$. Write $y_j$ for the slot entries
of $(m/w)U_S H$. We claim that the scaled state is bounded for large
$m$ (with $S$ fixed) and
\begin{equation}\label{eq:grid}
 \frac1m\sum_{j=0}^m |y_j-g_S(j/m)|^2\longrightarrow0,
\end{equation}
taking bounded representatives at the finitely many discontinuities.

For the first block $([0,v],\tau)$, with $b=\lfloor mv\rfloor$, the
scaled input at zero is $m/w$ after merging. Thus the output at
$0\le i\le b$ is
\[
 \frac{m}{w}(P_b^R)_{i0}=p^v_\tau(vi/b,0)+o(1)
\]
uniformly by \eqref{eq:limit}. This proves both assertions after that
block. Subsequent moves are averages and preserve
the bound. The slots remain nonincreasing, since each update is between
adjacent values. On a direct trip all slot changes have the same sign,
so by conservation their total absolute size equals $\alpha$ times the
absolute change of the scaled carry, which is bounded. Thus the mean
square change during such a trip is $O_S(1/m)$.

For each subsequent block, replace the input slots by samples of the
current density, copying the starting slot into the carry. By weighted
contraction, an error tending to zero in the norm of \eqref{eq:grid}
still tends to zero after the block. The extra weight at the starting
site contributes only $O_S(1/m)$ to squared error. For sampled data
\eqref{eq:limit} gives Riemann sums for the translated kernel integral.
They converge uniformly over the block by uniform continuity of the
kernel and piecewise continuity of the input. Rounding the endpoints
shifts the normalized positions by $O_S(1/m)$ and affects at most two
boundary samples in the exterior comparison. This proves \eqref{eq:grid}
inductively.

Concatenate the walk for $S$ with the reverse of the walk for $S'$.
The product is $U_{S'}^* U_S$ by self-adjointness of each projection
and idempotence at the join. The terminal carry and slot zero agree.
In the weighted state space we obtain
\[
 f(J)=\frac{\ip{U_{S'}H}{U_SH}}{w},\qquad
 \frac{m f(J)}{w}=\frac1m
 \ip{(m/w)U_{S'}H}{(m/w)U_SH}\longrightarrow \int_0^1 g_S g_{S'} .
\]
Here \eqref{eq:grid} applies to both vectors, and the separate carry
contributes $O(1/m)$. The parameter $t=t(m)$ of Lemma~\ref{lem:walk}
satisfies $t\sim A m^3$, where $A=2(\cost(S)+\cost(S'))/\kappa$.

For every large $n$ take the largest $m$ for which $t(m)\le n-3\log_q n$.
Comparing with $t(m+1)$ gives $m\sim(n/A)^{1/3}$, and
$t/q^{n-t}=o(1)$. With $\ell=n-t$, \eqref{eq:pad} gives
\[
 \frac{n^{1/3}D_q(n)}{q^n}
 \le \left(1+\frac{(q-1)t+1}{q^\ell}\right)
 \frac{n^{1/3}}{m}\,\frac{w}{q}\,\frac{m f(J)}{w}.
\]
Taking the upper limit gives \eqref{eq:pair} since
$(w/q)A^{1/3}=(2(\cost(S)+\cost(S'))/(q(q-1)))^{1/3}$.
\end{proof}
\begin{corollary}\label{cor:mean}
Let $S$ be a random schedule with $\cost(S)\le C$ almost surely and
$\E\norm{g_S}_2<\infty$. Then
\begin{equation}\label{eq:mean}
 \limq\le\left(\frac{4C}{q(q-1)}\right)^{1/3}\norm{\E g_S}_2^2 .
\end{equation}
\end{corollary}
\begin{proof}
Take an independent copy $S'$ and average \eqref{eq:pair}, bounding the
cost sum by $2C$. Tonelli's theorem and independence give
$\E\int g_S g_{S'}=\int(\E g_S)^2$.
\end{proof}
The limit in $m$ was taken for each fixed pair before averaging. In
particular no uniform discretization estimate for arbitrarily short
random intervals is needed. Independence is useful here. Reversing
the same walk would give $\E\norm{g_S}_2^2$, which can be larger.

\subsection{What a fixed interval gives}\label{sec:fixed}
Take one step on $[0,1]$ of duration $t/2$ in each schedule.
By cosine orthogonality the squared norm in \eqref{eq:mean} is
$\Theta(t)=\sum_{j\in\Z}e^{-\pi^2 j^2t}$. Thus
\[
 \limq\le\left(\frac{2}{q(q-1)}\right)^{1/3} t^{1/3}\Theta(t).
\]
For $q=3$ this is precisely the family of constants in
\cite[formula (3)]{costa} with $t=3c/4$.
The improvement in Theorem~\ref{thm:main} holds over this entire family.
Indeed, after removing the common digit factor and cubing, we have
\[
 t\Theta(t)^3\ge\frac{27}{100}>\frac{64}{243}
       =\left(\frac43\right)^3\frac19 .
\]
For $t\ge27/100$ use $\Theta(t)\ge1$. For $1/5\le t\le27/100$
we have $\Theta(t)>1+2/16$ since $\pi^2<10$ and $e^{2.7}<16$.
For $t\le1/5$, periodize $e^{-x^2/t}/\sqrt{\pi t}$ with period one.
Its Fourier coefficients are $e^{-\pi^2j^2t}$ by the Gaussian integral,
so evaluating the absolutely convergent series at zero gives
$\Theta(t)\ge1/\sqrt{\pi t}$, as required.

Numerically, $t^{1/3}\Theta(t)$ attains its minimum $0.73630\ldots$ near
$t=0.2656$, where $t\Theta(t)^3\approx0.3992$. The best fixed interval
therefore gives $\Lambda_q\le0.73630\,(2/(q(q-1)))^{1/3}$, which is
$0.7364$ for $q=2$ and $0.5106$ for $q=3$. The constant of
Theorem~\ref{thm:main} is smaller by the factor
$\frac43\,9^{-1/3}/0.73630\ldots\approx0.8706$ for every $q$.

\section{Averaging over moving intervals}\label{sec:triangle}
For $0<L\le1$ set $h_L(x)=2(L-x)_+/L^2$ on $[0,1]$, where
$z_+=\max(z,0)$. These densities satisfy
\begin{equation}\label{eq:derivative}
 \dot h_L(x)=\frac{2(2x-L)}{L^3}\ind_{(0,L)}(x),\qquad
 \norm{h_1}_2^2=\frac43 ,
\end{equation}
where the dot is differentiation in $L$ in the $L^2$ norm.
Indeed the difference quotients converge away from $x=L$ and are
locally bounded in $L$ uniformly in $x$.

To increase the width parameter by $\delta>0$ with $L+\delta\le1$,
choose a single interval and a duration according to
\begin{equation}\label{eq:random}
 \text{joint density of }(u,v)=\frac{6(v-u)}{L^3}\ind_{\{0<u<v<L\}},
 \qquad \tau=\frac{\delta L^2}{6(v-u)} .
\end{equation}
The density integrates to one, and every choice has cost $\delta L^2/6$.
The product of the density and duration is $\delta/L$ throughout the
triangle of allowed endpoints. This cancellation will turn the net
change of a line into the derivative in \eqref{eq:derivative}.

One way to see the choice of weights is to ask how much heat time a
point $x\in(0,L)$ receives on average. Dividing by $\delta$, the answer is
\[
 \frac1L\int_0^x\!\int_x^L\dd v\dd u=x(1-x/L).
\]
On $(0,L)$, the derivative in $x$ of $x(1-x/L)\partial_x h_L$
equals $\dot h_L$. The next lemma justifies the resulting first-order
approximation, including the effect of the endpoints.
\subsection{One step on a triangular density}
Write $K_{L,\delta}$ for the expectation of the heat operator in
\eqref{eq:random}, always using the identity off the chosen interval.
It is a contraction on $L^2[0,1]$.

\begin{lemma}\label{lem:local}
There is an absolute constant $C_0$ such that for $0<L<L+\delta\le1$,
\[
 \norm{K_{L,\delta}h_L-h_L-\delta\dot h_L}_2
 \le C_0\,\delta^{5/4}L^{-7/4}.
\]
\end{lemma}
\begin{proof}
For an interval $[0,a]$ write $P^a_\tau$ for the integral operator
with kernel \eqref{eq:kernel}. For either endpoint $e\in\{0,a\}$ let
\[
 Q^a_{\tau,e}(x)=\frac1\tau\int_0^\tau p^a_s(x,e)\dd s
 \quad(0\le x\le a),
\]
extended by zero on the rest of $\R$. These are probability densities.
For an affine function $\ell(x)=c-\beta x$ on $[0,a]$ we claim
\begin{equation}\label{eq:line}
 P^a_\tau\ell-\ell=\beta\tau(Q^a_{\tau,a}-Q^a_{\tau,0}).
\end{equation}
Both sides integrate to zero. For $\nu\ge1$ put $\xi=\pi\nu/a$.
Then $\int_0^a\ell(x)\cos(\xi x)\dd x=\beta(1-(-1)^\nu)/\xi^2$.
On the left this coefficient is multiplied by $e^{-\tau\xi^2}-1$.
On the right the coefficient is
$\beta((-1)^\nu-1)\int_0^\tau e^{-s\xi^2}\dd s$, the same number.
Equality follows by density of cosine polynomials in $C[0,a]$, since
$\cos(\pi x/a)$ is one-to-one and its powers are cosine polynomials.

For fixed length $a=v-u$, integrate the translates of \eqref{eq:line}
over $0<u<L-a$. Here $\beta=2/L^2$. Using \eqref{eq:random} and writing
$*$ for convolution on $\R$ gives
\begin{equation}\label{eq:conv}
 \frac{K_{L,\delta}h_L-h_L}{\delta}
 =\frac2{L^3}\int_0^L
 \ind_{[0,L-a]}*(Q^a_{\tau,a}-Q^a_{\tau,0})\dd a,\qquad
 \tau=\frac{\delta L^2}{6a}.
\end{equation}
All integrals are justified in $L^1$ by the unit masses. Replacing
$Q^a_{\tau,e}$ by point mass at $e$ gives $\dot h_L$. Indeed for $0<x<L$,
\[
 \int_0^L\big(\ind_{[a,L]}(x)-\ind_{[0,L-a]}(x)\big)\dd a
 =x-(L-x)=2x-L .
\]

To bound the replacement error let $Y$ have density $Q^a_{\tau,e}$.
The first cosine mode of \eqref{eq:kernel} gives
\[
 \E\left[1-\cos\frac{\pi(Y-e)}a\right]
 =\frac1\tau\int_0^\tau(1-e^{-\pi^2s/a^2})\dd s
 \le \frac{\pi^2\tau}{2a^2}.
\]
For $|z|\le a$, $1-\cos(\pi z/a)\ge2z^2/a^2$. Consequently
$\E|Y-e|^2\le\pi^2\tau/4$. Two translates of an interval indicator
by $Y$ and $e$ differ in $L^2$ norm by at most $\sqrt{2|Y-e|}$.
The triangle inequality and Jensen's inequality therefore bound the
norm of each convolution error by $C\tau^{1/4}$ uniformly in $a$.
After multiplying \eqref{eq:conv} by $\delta$, the total error is at most
\[
 \frac{4C\delta}{L^3}\int_0^L
          \left(\frac{\delta L^2}{6a}\right)^{1/4}\dd a
 \le C_0\,\delta^{5/4}L^{-7/4}.\qedhere
\]
\end{proof}
\subsection{Initialization and iteration}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
Fix $0<\eps<1$. Draw $b$ with density $2b/\eps^2$ on $(0,\eps)$
and begin the schedule by heating $[0,b]$ for time $\eps$. This costs
at most $\eps^2$. The uniform densities on these intervals mix to the
desired initial profile, since
\[
 \int_0^\eps\frac{2b}{\eps^2}\frac{\ind_{[0,b]}(x)}{b}\dd b
 =h_\eps(x).
\]
By \eqref{eq:kernel} and $b\le\eps$,
\[
 \norm{p^b_\eps(\cdot,0)-1/b}_{L^2[0,b]}
 \le \frac2{\sqrt b}\sum_{\nu\ge1}e^{-\pi^2\nu^2\eps/b^2}
 \le \frac2{\sqrt b}\sum_{\nu\ge1}e^{-\pi^2\nu^2/\eps}.
\]
Since $\E b^{-1/2}=4/(3\sqrt\eps)$, the mean first density $g_0$
satisfies
\[
 \norm{g_0-h_\eps}_2\le
 \frac8{3\sqrt\eps}\sum_{\nu\ge1}e^{-\pi^2\nu^2/\eps}
 =:\rho(\eps)\longrightarrow0\quad(\eps\downarrow0).
\]
In particular the expected $L^2$ norm is finite at this and every
subsequent step.

For a positive integer $N$ put $\delta=(1-\eps)/N$ and
$L_i=\eps+i\delta$ for $0\le i\le N$. Independently at each $i<N$
apply \eqref{eq:random} with $L=L_i$, also independently of $b$.
The successive mean densities obey $g_{i+1}=K_{L_i,\delta}g_i$.
For $L\ge\eps$,
\[
 \norm{h_{L+\delta}-h_L-\delta\dot h_L}_2=O_\eps(\delta^{3/2}).
\]
Indeed the pointwise remainder is $O_\eps(\delta^2)$ on $[0,L]$
up to endpoints and $O_\eps(\delta)$ on the new strip of length $\delta$.
By contraction and Lemma~\ref{lem:local},
\[
 \norm{g_{i+1}-h_{L_{i+1}}}_2
 \le\norm{g_i-h_{L_i}}_2+O_\eps(\delta^{5/4}).
\]
Summing gives $\norm{g_N-h_1}_2\le\rho(\eps)+O_\eps(N\delta^{5/4})$,
where $N\delta^{5/4}\to0$ for fixed $\eps$.
Every schedule has cost at most
$\eps^2+\sum_{i<N}\delta L_i^2/6\le\eps^2+(1-\eps^3)/18$.
Apply Corollary~\ref{cor:mean}, first letting $N\to\infty$ with
$\eps$ fixed, then $\eps\downarrow0$. The resulting bound is
\[
 \limq\le\left(\frac{4}{18q(q-1)}\right)^{1/3}\norm{h_1}_2^2
 =\frac43\left(\frac2{9q(q-1)}\right)^{1/3}.\qedhere
\]
\end{proof}

\section{Remarks}
Corollary~\ref{cor:mean} reduces the problem to a trade-off between the
cost of a random schedule and the squared norm of its mean density. The
triangular density $2(1-x)$ at cost $1/18$ is one admissible choice. We do
not know whether it is optimal among random schedules, nor what the best
constant obtainable by this method is. The saving of order $n^{1/3}$
reflects the scaling of Lemma~\ref{lem:limit}: heat time of order one on
$m$ sites takes order $m^3$ steps. Closing the remaining factor of order
$n^{1/6}$ between the upper and lower bounds appears to require a
different construction.


\begingroup\small
\begin{thebibliography}{5}\setlength{\itemsep}{2pt}
\bibitem{alexeev}
B. Alexeev, \href{https://github.com/plby/lean-proofs/blob/main/pdf/Erdos1b.pdf}{\emph{Reflected layers and a cube-root saving for distinct subset sums}},
mathematical exposition, 2026. See also the
\href{https://github.com/plby/lean-proofs/blob/main/src/latest/ErdosProblems/Erdos1b.lean}{Lean development}.
\bibitem{costa}
S. Costa, \emph{A quantitative bound for the Erd\H{o}s--S\'ark\"ozy problem},
\href{https://arxiv.org/abs/2609.06303v2}{arXiv:2609.06303v2}, 2026.
\bibitem{dutta}
S. Dutta, \emph{The greedy algorithm for dissociated sets},
\href{https://arxiv.org/abs/2601.07068v4}{arXiv:2601.07068v4}, 2026.
\bibitem{es}
P. Erd\H{o}s and A. S\'ark\"ozy,
\href{https://doi.org/10.1016/0012-365X(92)90119-Z}{\emph{Arithmetic progressions in subset sums}},
Discrete Math. \textbf{102} (1992), 249--264.
\bibitem{korsky}
S. Korsky, \emph{Arithmetic progression-free subset-sum sets},
\href{https://arxiv.org/abs/2606.24139}{arXiv:2606.24139}, 2026.
\end{thebibliography}
\endgroup
\end{document}